\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,needspace}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}
\usepackage{aimr-frontmatter}
\newcommand{\PaperAssuranceStatus}[1]{%
  \par\noindent\textbf{Assurance status.} #1\par\medskip}
\ifdefined\pdfgentounicode\input{glyphtounicode}\pdfgentounicode=1\fi
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\GL}{\mathrm{GL}_2(\R)}
\newcommand{\editiondate}{13 November 2026}
\newcommand{\papertitle}{The orientation switch in contact-shift decagons}
\hypersetup{pdftitle={\papertitle},pdfauthor={Robert Barritz}}
\PaperTitle{\papertitle}
\PaperAuthors{Robert Barritz}
\PaperPublicVersion{1}
\PaperEditionDate{\editiondate}
\begin{document}
\PaperTitleBlock
\begin{abstract}
Near an affine-regular hexagon, the contact-shift family of symmetric
decagons has two competing orientations for the enclosing quadrilateral
in the vertex-index problem. We prove that a centered quadrilateral
attains the unrestricted minimum within the competing orientation.
Conditional on stated predecessor results, we derive distinct
second-order switches for the unrestricted and centered indices.
For bounded parameters the comparison gives
\(W(K)-V(K)\le h^2/4+c_*h^3+O(h^4)\) uniformly, where
\(h=\delta(K)\) and \(c_*=(36+35\sqrt2)/48\).
The cubic coefficient is attained asymptotically within the family.
\end{abstract}
\PaperAssuranceStatus{These results are provisional. An AI component
review reconstructed the metric and enclosure arguments and checked
the cost expansions. The global index comparisons use specified
earlier results. Exact finite checks test the algebra and selected
enclosures. Treating the conclusions as established still requires
further verification of the continuous arguments and their
dependencies. Qualified human mathematical examination and formal
proof verification are undocumented.}

\section{The orientation tie}

For an origin-symmetric planar convex body \(K\) with interior, write
\(N_K(x)=\inf\{t>0:x\in tK\}\) for its gauge. The vertex index \(V(K)\)
is the infimum of the sum of the gauges of the actual extreme vertices
over enclosing convex polygons \cite{bl}. Let \(W(K)\) restrict the
same problem to origin-symmetric quadrilaterals with four actual vertices.
The centering gap is \(W(K)-V(K)\). For \(e_1=(1,0)\), \(e_2=(0,1)\)
and \(H=\conv\{\pm e_1,\pm e_2,\pm(1,1)\}\), use the untranslated
linear distance excess
\[
 \delta(K)=\inf\{\rho-1:H\subset LK\subset\rho H,\ L\in\GL,\ \rho\ge1\}.
\]

The contact-shift preprint \cite{cs} gives decagons with a cubic
centering-gap coefficient approaching \((36+35\sqrt2)/48\). Its
cost comparison takes \(h\) to zero at fixed \(\beta\), below
\(\sqrt2/3\). The first-order separation between the diagonal and
competing orientations vanishes at that endpoint. At a distance
of order \(h\) from the endpoint, the old first-order comparison
cannot choose the minimizing orientation.

We resolve this competition by a comparison at the level of actual
enclosures. The two radial corners of any competing quadrilateral can
be moved to the split-vertex rays in a lower bound for its full cost.
At fixed total radial scale, the two remaining corner costs then
reduce to a sum of reciprocals. Centering attains this lower bound.
Consequently the competing orientation contributes the same cost to
both index problems. We compute their second-order switch locations.
The centering lemma and the resulting exact minimum identity
\eqref{eq:gapmin} control the gap even when the parameters follow
a switch.

\paragraph{Index premises.}
\textbf{H1} is the hexagon value \(V(H)=W(H)=C_*=3+2\sqrt2\) and
the bound of six for a genuine enclosing pentagon \cite[Theorem~1.1 and
\S5]{hex}. \textbf{H2} is the complete equality classification for
the enclosing quadrilaterals, including the three limiting orientations
\cite[Lemma~3.1]{oct}. We also use the actual-enclosure lower
comparisons inside the proof of \cite[Proposition~4.1]{nl} and the
diagonal reduction of \cite[\S2.1]{cs}, with their applications made
explicit below. These premises and comparisons come from the author's
own provisional, AI-assisted preprints, for which no refereeing is
documented. The metric proof uses the construction and its contacts.

\section{Family and statement}\label{sec:construction}

The constants used below are
\[
\begin{gathered}
 r=\sqrt2,\quad T=1+r,\quad G=2+r,\quad \tau=r-1,\quad
 s_0=2-r,\quad B=T/2,\quad \beta_* = r/3,\\
 a_c=(9+8r)/4,\qquad b_*=33/4-5r,\qquad z_*=T^2/4,\qquad
 c_0=(11r+4)/16,\\
 a_\beta=a_c+\beta G/2,\qquad b_\beta=b_*+\beta s_0/2,\qquad
 c_*=(36+35r)/48.
\end{gathered}
\]
In the family of \cite[\S3]{cs}, put
\[
\begin{gathered}
 P_h=1+h,\quad \Gamma=G-ah,\quad \sigma=s_0+(b+s_0-\beta\tau)h,\\
 U_y=1+\beta h-\beta h^2/\sigma,\\
 d=\frac{\Gamma h U_y}{1+\Gamma\beta h},\quad
 M=\begin{pmatrix}P_h&\beta h\\d&U_y\end{pmatrix},\qquad
 v=M^{-1}\binom{1-h^2/(1-d)}{P_h},\\
 z=M^{-1}\binom{-\sigma}{P_h-\sigma},\\
 v=(A,D),\quad z=(-s,z_y),\quad U=1-h,\quad J=\Gamma h,\\
 w=(-U,J),\qquad K=\conv\{\pm e_1,\pm v,\pm e_2,\pm z,\pm w\}.
\end{gathered}
\]
The names of the three orientations refer to the radial rays of the
limiting equality family. They are \(e_2\) for orientation zero,
\(e_1\) for the competing orientation, and \((1,1)\) for the diagonal
orientation. Subscripts \(0,1,d\) indicate minima over enclosures near
these respective limiting families.

\begin{theorem}[Uniform orientation comparison]\label{thm:main}
Let \(I\subset(0,1)\) be a compact interval with \(\beta_*\) in its
interior, and let \(\mathcal B\subset\R^2\) be a bounded closed
parameter box. There is an \(h_0>0\), uniform on
\((a,b,\beta)\in\mathcal B\times I\), such that for \(0<h<h_0\) the
construction has ten extreme vertices and \(\delta(K)=h\).
Its optimal linear sandwich maps are \(\Phi M\) with \(\Phi H=H\).

Under the index premises, orientation zero is excluded and the
competing orientation has the exact equality \(V_1=W_1=C\).
Thus \(V=\min(V_d,C)\) and \(W=\min(W_d,C)\). There is an \(M_0>0\)
depending only on the parameter box and interval such that
\[
 W(K)-V(K)\le \tfrac14h^2+c_*h^3+M_0h^4
 \qquad(0<h<h_0).
\]
If \(\mathcal B\) contains \((a_{\beta_*},b_{\beta_*})\),
the cubic coefficient \(c_*\) is attained in the limit within that box.
\end{theorem}

The second-order switches describe how the two minima compete on the
path \(\beta=\beta_*-\lambda h\), \(a=a_\beta+\sqrt h\),
\(b=b_\beta+\sqrt h\). The cubic bound also allows bounded parameters
that vary across the diagonal cap and gauge thresholds.

\section{Exact distance and localization}\label{sec:metric}

\subsection{Uniformity of the exact sandwich}
All denominators in Section~\ref{sec:construction} are bounded away
from zero on the parameter box for small \(h\). In particular, the
formulas are analytic with uniform bounds on their derivatives near
\(h=0\). Write \(m\) for the scalar defined by \(z_y=1-s+smh\), with
the removable value \(m_0=G+r/2\) at \(h=0\). The first-order expansions
from \cite[\S3 and \S5]{cs} give
\[
 A=1-(1+\beta)h+O(h^2),\quad
 D=1-(T+\beta)h+O(h^2),\quad
 s=s_0+bh+O(h^2),\quad m=m_0+O(h).
\]
The successive ray determinants for
\(e_1,v,e_2,z,w,-e_1\) have positive limits \(1,1,s_0,\tau\)
in the first four positions. The fifth is \(\Gamma h>0\).
The turns at \(v,e_2\) have limits \(1,s_0\). The other turns,
at \(z,w,-e_1\), are respectively
\[
 sh\{m-(\Gamma-1)-mh\},\quad
 h\{(\Gamma-1)(1-s)-smh\},\quad
 h\{D+\Gamma(1-A)\}.
\]
Their leading coefficients after division by \(h\) are
\(s_0(m_0-T)=T\tau=1\) and \(1\). Reflection gives the other half
of the cycle. Thus the ten generators are genuine extreme vertices in
the stated order, uniformly on the box.

Put \(E=Me_1\), \(E_2=Me_2\), \(C_v=Mv\), \(J_z=Mz\),
\(E_w=M(-w)\), and \(L_*=1+h+\Gamma\beta h\). The exact inner
contacts are \(e_1\) on \([E,E_w]\), \((1,1)\) on \([E,C_v]\),
and \(e_2\) on \([E_2,J_z]\). The weights on the second endpoints
are, in that order,
\[
 \frac{1}{L_*},\qquad
 \frac{1-d}{1+h-d},\qquad
 \frac{\beta h}{\sigma+\beta h}.
\]
All lie in \((0,1)\) for small positive \(h\). These contacts and
their negatives give \(H\subset MK\).

For the outer inclusion the strip inequalities are
\(|x|,|y|,|y-x|\le1+h\). Three are equalities:
\(E_x=(C_v)_y=(J_z)_y-(J_z)_x=1+h\). At \(E\), the difference
\(E_x-E_y=1+h-d\) is below \(1+h\). At \(C_v\),
\(0<(C_v)_x<1\). At \(E_2\) the two near-tight tests are
\[
 (1+h)-U_y=(1-\beta)h+\beta h^2/\sigma>0,\qquad
 U_y-\beta h=1-\beta h^2/\sigma<1+h .
\]
At \(E_w\) one has the exact image
\[
 E_w=(1-(1+\Gamma\beta)h^2,-d(1+\Gamma\beta)h).
\]
The other near-tight strip there is \(1+O(h^2)<1+h\).
All remaining tests at these five images have strict limiting
slack. This proves \(MK\subset (1+h)H\). The exact inner support rows,
normalized to value one at the three contacts, are
\[
 u_1=(1,-h/d),\qquad
 u_2=\frac{(1-d,h)}{1+h-d},\qquad
 u_3=(-1+h/\sigma,1).
\]
They are supporting rows because the corresponding segments are
boundary edges of \(MK\).

\paragraph{Subtracting the finite contacts.}
Suppose there were arbitrarily small \(h_j>0\) and parameters in the
box with a competing linear map at factor at most \(1+h_j\).
Relative to \(M_j\) this map is \(L_j\). The two sandwiches bound
\(L_j,L_j^{-1}\). Every limit is a linear symmetry of \(H\), since
\(M_jK_j\to H\) and both bounding copies of \(H\) tend to \(H\).
After a subsequence and composition by a fixed symmetry, \(L_j\to I\).
For a nonsymmetry competitor set \(\epsilon_j=\|L_j-I\|>0\)
and take a unit limit
\[
 X=\lim_j\frac{L_j-I}{\epsilon_j}
   =\begin{pmatrix}x&y\\ q&t\end{pmatrix}.
\]
Subtract the exact outer contacts and the exact inner tests before
dividing by \(\epsilon_j\). The limiting outer rows are
\[
 x\le0,\qquad q+t\le0,\qquad s_0(x-q)+\tau(t-y)\le0.
\]
For the inner tests use \(L_j^{-1}e_1,L_j^{-1}(1,1),L_j^{-1}e_2\)
in the three supporting rows. The limits of those rows are
\((1,-1/G),(1,0),(-1,1)\), giving
\[
 q\le Gx,\qquad x+y\ge0,\qquad t-y\ge0.
\]
The inverse expansion contributes \(O(\epsilon_j)\) after
normalization. No relative rate of \(\epsilon_j\) and \(h_j\) enters.
Since \(x-q\ge(1-G)x\ge0\), the third outer row gives
\(x=q,\ t=y\). The remaining inequalities force all entries to zero,
contrary to unit norm. Thus only the maps \(\Phi M\), \(\Phi H=H\),
can realize a factor at most \(1+h\), uniformly on the box. Their
exact outer contacts rule out a smaller factor, proving \(\delta(K)=h\).

\subsection{The three limiting orientations}\label{sec:localization}
The diagonal centered trial at radial sum \(T\) from
\cite[\S2.1 and \S4]{cs} costs \(C_*+O(h)<6\). Its strict cap and
gauge margins persist uniformly since the limiting margins are
independent of the parameters. Each actual extreme vertex of an
enclosing polygon has gauge at least one, so a minimizer has at most
five vertices. For a triangle with vertices \(p_i\), let \(\alpha_i>0\)
be the barycentric weights of the origin. The point
\(-p_i/N_K(p_i)\in K\) forces \(N_K(p_i)\ge1/\alpha_i-1\).
Summing gives a cost of at least six \cite[Lemma 2.2]{nl}.
A common outer radius and a bound on costs give compactness of the
vertex lists. Deleting redundant vertices gives attainment.
For the centered problem a limit of centered quadrilaterals with a
common inball still has four actual vertices.

In a minimizing sequence as \(h\downarrow0\), gauges converge
locally uniformly and the limit list encloses \(H\). A redundant
limiting vertex, including a merged slot, still costs at least one.
Deleting it would give an enclosure of \(H\) costing at most
\(C_*-1\), contradicting H1. A genuine limiting pentagon would cost at
least six by H1. Thus the limits are genuine quadrilaterals of
cost \(C_*\). Complete H2 gives the full equality segments, including
their endpoints. The radial rays lie along \(e_2\) in orientation
0, along \(e_1\) in orientation 1, and along \((1,1)\) in the diagonal
orientation. Write \(V_j,W_j\) for the minima in neighborhoods of
these families, using the centered restriction for \(W_j\).

\paragraph{Excluding orientation 0.}
For a hypothetical sequence of minimizers in orientation 0 take a
subsequence with \(\beta\to\beta_\infty\in I\) and compare to the
fixed generic old octagon
\[
 O_h=\conv\{\pm e_1,\ \pm e_2,\
    \pm(1-(1+\beta_\infty)h,1-(T+\beta_\infty)h),\
    \pm(-1+h,Gh)\}.
\]
The genericity requirement in \cite[normal form (13)]{nl} holds
since \(0<1<G\). Removing \(\pm z\) from \(K\) gives the same
vertices up to \(O(h^2+h|\beta-\beta_\infty|)=o(h)\). The common
inball gives \(O_h\subset(1+o(h))K\). The one-sided comparison of
gauges on actual enclosures in \cite[\S4]{cs} incurs only
\[
 O(h^2)+O(h|\beta-\beta_\infty|)+O(h)|p_\perp|=o(h)
\]
in the cost. Here \(p_\perp=o(1)\) denotes the transverse coordinate
of a localized radial vertex. In that comparison the matching
coordinate forms give the estimate at the stars, and the common
long-form coefficient on the limiting radial ray gives the last term
at a radial vertex. Using the fixed old jet makes the freezing error
\(o(h)\). The comparison is made after dilating an actual enclosure
of \(K\), so it is the lower estimate for actual enclosures in
\cite[\S3.1 and (11)--(12), (15), (18), (20)]{nl} that applies. The first-order
coefficient \(\kappa_0=B(2-r-\beta_\infty)\) exceeds the diagonal
coefficient \(\kappa_d=B(-T+2\beta_\infty)\) by
\(3B(1-\beta_\infty)>0\). The centered diagonal trial attains the
smaller coefficient to first order. This contradiction excludes
orientation 0 uniformly for both problems. Hence only the diagonal
and orientation 1 can minimize.

\section{Exact centering in orientation 1}\label{sec:competing}

\begin{lemma}\label{lem:centering}
For small positive \(h\) there is a uniform neighborhood of the
full orientation-1 equality segment on which an actual centered
quadrilateral attains the unrestricted lower bound after
minimization. In particular \(V_1=W_1\).
\end{lemma}

\begin{proof}
\par\smallskip\noindent\textbf{A lower cost for actual enclosures.}\enspace
Write \(w=(-U,J)\) with \(U=1-h,\ J=\Gamma h\), and let
\(\theta=1/\Gamma\). Put
\[
 q=(-Q+\theta y,y),\qquad
 t=(S-\theta Y,-Y),\qquad Z=Q+S.
\]
These are the two radial vertices of an arbitrary nearby actual
quadrilateral. At the equality segment \(Z=T\), \(Q,S\in[1,r]\),
and \(y=Y=0\). Let \(n_0=(1,(1-A)/D)\) and
\(n_1=((1-D)/A,1)\) be the supporting forms of \(e_1v\) and \(ve_2\).
The row \(n_3=(-1,\theta)\) supports the edge \([-e_1,w]\).
Let \(n_\ell\) be the support form of \(wz\), normalized to one
at each endpoint. Evaluating \(n_3,-n_0,n_\ell\) at \(q\) gives
\[
 N_K(q)\ \ge\ Q+E_Q(y),\qquad
 E_Q(y)=\max\{0,-a_hy,b_h(y-QJ)\},
\]
where \(a_h=\theta+(1-A)/D\) and
\(b_h=\theta n_{\ell,x}+n_{\ell,y}\). In the last term we used
\(q=Qw\) at \(y=QJ\). Both slopes are positive in magnitude,
since \(a_h\to1/G\) and \(b_h\to1-1/G\).
Inversion gives \(N_K(t)\ge S+E_S(Y)\).

The order from \(q\) through \(p,t\) to the lower star is clockwise,
so the interior is on the right of each directed side.
For the upper corner \(p\), the edges to \(q,t\) must keep \(e_2,v\)
on the interior side, respectively. The resulting two exact
inequalities are
\begin{align}
 (y-1)p_x+(Q-\theta y)p_y&\ge Q-\theta y,\label{eq:upperanchor1}\\
 (D+Y)p_x+(S-A-\theta Y)p_y&\ge DS+(A-D\theta)Y.\label{eq:upperanchor2}
\end{align}
At \(h=y=Y=0\) their rows are \((-1,Q),(1,S-1)\) with
determinant \(-(Z-1)\). The vertical objective is their sum divided by
\(Z-1\). Thus both dual weights expressing \(n_1\) in these rows
are strictly positive in a fixed neighborhood of the full limiting
segment. The \(n_1\)-value at the intersection, with both inequalities
tight, bounds \(N_K(p)\) below. The reflected lower corner has the
same bound with \(Q,S\) and \(y,Y\) interchanged. Denote the sum of
these two selected star values by \(F(y,Y)\), holding \(Q,S\)
and the body parameters fixed.

\par\smallskip\noindent\textbf{Clipping both radial coordinates.}\enspace
This follows the full-objective plateau comparison of
\cite[\S4.2, (21)--(22)]{nl}, using the actual decagon support
forms to obtain an exact lower bound.
At \(h=y=Y=0\) the upper intersection is
\((Q,Z)/(Z-1)\). Differentiation of
\eqref{eq:upperanchor1}--\eqref{eq:upperanchor2}, using
\(\theta_0=1/G\), gives
\[
 \partial_y p_y=\frac{\theta_0-Q}{(Z-1)^2},\qquad
 \partial_Y p_y=\frac{\theta_0+S-1}{(Z-1)^2}.
\]
The derivative of \(F\) in either coordinate is consequently
\((2\theta_0-1)/(Z-1)^2\) at this limit. At \(Z=T\) the
limiting one-sided slopes of the full lower objective
\(Z+F+E_Q+E_S\) in \(y\), on the intervals separated by \(0,QJ\),
are
\[
 -\tfrac12,\qquad \theta_0-\tfrac12,\qquad \tfrac12.
\]
The same holds for \(Y\) with breakpoints \(0,SJ\). The signs
persist on a fixed neighborhood of the full limiting segment by
continuity. Choose a smaller neighborhood so that moving first
\(y\) to \(QJ\) and then \(Y\) to \(SJ\) stays in the larger one.
The bounds \(QJ,SJ=O(h)\) are uniform. Integrating the signed
slopes gives a lower cost at \(q=Qw,\ t=-Sw\). This compares lower
functions, so no intermediate polygon need enclose \(K\).
The comparison covers actual enclosures even when their transverse
coordinates tend to zero more slowly than \(h\).

\par\smallskip\noindent\textbf{Centering at fixed \(Z\).}\enspace
In the basis \((-w,e_2)\), write \(v=(u,v_*)\) where
\(u=A/U\) and \(v_*=D+Ju\). Put \(k=v_*-1\),
\(d_Q=Z-u+kQ\), and \(d_S=Z-u+kS\). In these coordinates
the upper intersection obeys \(p_x=Q(p_y-1)\),
\(p_y=v_*Z/d_Q\), and its selected star form is \((-k/u,1)\).
Combining its value and the reflected value gives the relaxed cost
\[
 Z+\frac{v_*Z^2}{u}\left(\frac{1}{d_Q}+\frac{1}{d_S}\right)
       -\frac{(2v_*-k)Z}{u}.
\]
The denominators tend to \(Z-1>0\). At fixed \(Z\) their
sum is fixed. The excess over the centered choice is exactly
\begin{equation}\label{eq:reciprocalexcess}
 \frac{v_*Z^2}{u}
   \frac{k^2(Q-S)^2}{d_Qd_S(d_Q+d_S)}.
\end{equation}
Since \(k=(1-\beta)h+O(h^2)>0\) for uniformly small positive
\(h\), this excess is strictly positive unless \(Q=S\).
No uniform positive lower bound for \(k\) as \(h\to0\) is needed.

\par\smallskip\noindent\textbf{Attainment and the scalar minimum.}\enspace
For \(Q=S=Z/2\) and \(Z\) near \(T\), the limiting upper corner
is \((Z/(2(Z-1)),Z/(Z-1))\). The two anchors \(e_2,(1,1)\)
are interior points of their selected sides and all four corners
have strict turns. The points \(\pm e_1\) lie inside the polygon
since \(Z/2>1\), and \(z\) tends to a strict convex combination
of \(-e_1\) and \(e_2\). The split point tends to \(-e_1\).
Thus the nonselected tests have strict limiting slack, and the four
selected tests hold exactly by the intersections. The radial
gauges equal their scale since \(w\in\partial K\). At the limiting
upper corner \(p_x=p_y/2\), so the other limiting support
values in absolute value are strictly smaller than
\(n_1(p)=p_y\). This remains true for small \(h\).
The centered intersection therefore realizes the lower comparison.

For the scalar problem set
\[
 c=\frac{v_*+1}{2},\qquad P=1-\frac{k^2}{u(v_*+1)},\qquad
 R=\frac{4v_*}{v_*+1}.
\]
The centered cost is \(PZ+RZ/(cZ-u)\). Its second derivative
is \(2Ruc/(cZ-u)^3>0\) near \(T\). Its minimizing radius and value
are
\begin{equation}\label{eq:common1}
 Z_1=\frac{u+\sqrt{Ru/P}}{c},\qquad
 C=\frac{(\sqrt{Pu}+\sqrt R)^2}{c}.
\end{equation}
The radius tends to \(T\), so the strict-slack containment applies at the optimal \(Z_1\).
This proves the lemma.
\end{proof}

\section{The two orientation switches}\label{sec:switches}

\subsection{The diagonal reduction}
Let \(n_u=(-1+mh,1)\) support \(ze_2\) and \(L=A-D\).
For the diagonal orientation the radial corners are \(-Qv,Sv\),
and the upper star in the source coordinates is
\[
 p(Q,S)=\frac{(AS(LQ-1),\,DQ(1+LS))}{AQ+DS-1},
 \qquad
 F_h(Q,S)=Q+S+n_u\bigl(p(Q,S)+p(S,Q)\bigr).
\]
We use the fixed-\(Z\) actual-enclosure comparison of
\cite[\S2.1]{cs}. Its anchor comparison and split-side tests
use \cite[\S\S3.2 and 4.1--4.2]{split}. Order \(Q\le S\) by
central reflection.
Define \(C_h=\Gamma/(\Gamma A-D)\) and let \(Q_g(Z)\) be the
root near \(\tau Z\) of \(D_g(Q,Z)=(z_y,s)p(Q,Z-Q)=0\).
The fixed-\(Z\) optimum and its opposite radius are
\begin{equation}\label{eq:diagonalclip}
 Q^\sharp(Z)=\max\{1,Z-C_h,Q_g(Z)\},\qquad
 S^\sharp(Z)=Z-Q^\sharp(Z).
\end{equation}
The resulting cost is \(F_h(Q^\sharp,S^\sharp)\). The centered
cost is \(F_h(Z/2,Z/2)\), with strict cap and gauge margins.

\begin{lemma}[Uniform diagonal comparison]\label{lem:uniformdiagonal}
On the parameter sets of Theorem~\ref{thm:main}, there is one
neighborhood of the full diagonal equality segment and one
small-\(h\) range on which \eqref{eq:diagonalclip} and the centered
comparison hold for actual enclosures.
\end{lemma}
\begin{proof}
We verify the estimates in \cite[\S2.1]{cs} on a fixed compact
neighborhood of \(1\le Q\le S,\ Z=T\). The parameter box and \(I\)
are compact. The formulas for \(A,D,z,\Gamma,m\) extend analytically
to \(h=0\), with the removable value for \(m\) in
Section~\ref{sec:metric}. Their zeroth-order values and
\((A-D)/h\to r\) are independent of the parameters.

Write the radial corners of an actual enclosure in the coordinates
of \cite[\S3.2]{split} as
\(q=-Qv+d_h\xi(1,-1)\), \(t=Sv+d_h\zeta(1,-1)\), where
\(d_h=AD/[(A+D)(A+D-1)]\). Their gauge sum is at least
\(Z+(|\xi|+|\zeta|)/3\), and \((1-Q)_+\le|\xi|\).
For the first star, the two anchor rows are
\((q_y,-q_x-1)\) and \((1-t_y,t_x)\); the other star uses the
reflected rows. At \(h=\xi=\zeta=0\) the determinants are \(1-Z\)
and both support forms for each star have weights \(1/(Z-1)\)
on its rows.
Hence the determinants stay away from zero and the weights stay
positive on a common neighborhood. At \(h=\xi=\zeta=0\), the
transverse differential of the first tight \(n_u\)-value is
\(((Q-1/2)d\xi+(S-1/2)d\zeta)/(Z-1)^2\). The reflected star
negates this differential, so the sum cancels for every \(Z\)
in the neighborhood \cite[\S3.2]{split}. Shrink the neighborhood so the sum loses at
most \((|\xi|+|\zeta|)/6\) under transverse displacement.

The other star gauges have strict limiting gaps, apart from the
form \(n_\ell\) supported at \(z,w\).
Write \(n_u-n_\ell=k_h(z_y,s)\). Evaluating at \(w\) gives
\(k_h/h\to(m_0-T)/\tau>0\), uniformly. Thus the extra gauge
costs at the radial contacts are
\(k_h([-D_g(Q,Z)]_++[-D_g(S,Z)]_+)\); displacing the
tight intersections changes this sum by at most
\(O(h)(|\xi|+|\zeta|)\). The positive anchor weights bound the
cost of the actual stars below by the tight values plus a fixed
multiple of the nonnegative anchor residuals. If \(E\) is the sum
of \(|\xi|+|\zeta|\) and those residuals, the actual cost is
therefore at least the radial contact cost plus \(cE\) for one
\(c>0\). Invertibility of the anchor rows also puts all four actual
corners within \(O(E)\) of the radial contacts.

For either radius \(R=Q,S\), the radial split-side determinant is
\[
 \frac{AhZ(\Gamma A-D)(C_h-R)}{AR+D(Z-R)-1}.
\]
The factor multiplying \(C_h-R\) is comparable to \(h\) on the
common neighborhood. Since the actual determinants are
nonnegative, raising \(Q\) to \(\max\{Q,1,Z-C_h\}\) at fixed \(Z\)
requires a change of at most \(O(E/h)\). The corrected \(Q\) is at most \(Z/2\)
since \(C_h\to r>T/2\). The corrected contacts contain the body:
the anchor equalities persist, \(\pm v\) are on the two radial
segments, \(z,-z\) have strict limiting side slack, and the only
additional split-side conditions are these two determinants.
The other split-side tests and all four turns have strict limiting
margins on the compact segment.

For \(\Pi=QS\), the rational product derivative in
\cite[\S5]{cs} has denominator bounded away from zero. Its
numerator is \(O(h^2)\), since \(A-D=O(h)\) and
\(D-(1-mh)A=O(h)\). After division by \(h^2\) it extends
analytically, with limiting value
\[
 k_2(Z)=\frac{2rZ\{(m_0-r)(Z-1)-r\}}{(Z-1)^3},
 \qquad k_2(T)=T^2.
\]
Thus \(\partial_\Pi F_h\) is positive, and it and its first
derivatives in \(Z,\Pi\) are \(O(h^2)\) on a common \(Z\)-interval.
The containment correction increases \(F_h\) by at most
\(O(h)E\), absorbed by \(cE\), and cannot increase the extra
gauge costs: \(D_g\to(Q-\tau Z)/(Z-1)\) with
\(\partial_Q D_g\to 1/(Z-1)\), and the opposite extra cost
vanishes since \(S\ge Z/2>\tau Z\). On the feasible interval
the slope of the extra cost, when positive, is bounded above
by \(-c' h\) for some \(c'>0\), dominating the \(O(h^2)\)
slope of \(F_h\). After the extra cost vanishes \(F_h\)
increases with \(Q\) up to \(Z/2\). This gives
\eqref{eq:diagonalclip}. For a centered actual enclosure
the raw radii are already equal; the cap and both gauge tests
have strict slack at the centered contacts. All estimates are
uniform by compactness. This uses the local comparison of
\cite[\S2.1]{cs}, without extending its fixed-\(\beta\)
orientation exclusion.
\end{proof}

On the square-root-slack path
\begin{equation}\label{eq:tiepath}
 \beta=\beta_*-\lambda h,\qquad a=a_\beta+\sqrt h,\qquad
 b=b_\beta+\sqrt h,
\end{equation}
the cap margin at the relaxed endpoint minimizing radius \(Z_e\)
is \(h^{3/2}/T^2+O(h^2)\) and the gauge residual there is
\((T/r)h^{3/2}+O(h^2)\) by \cite[\S5]{cs}. The gauge residual
is multiplied by the positive \(k_h\) in the star comparison.
The endpoint choice \(Q=1,S=Z_e-1\) therefore attains the
unrestricted diagonal minimum. The centered scalar optimum is
already attained. These conclusions concern the diagonal
orientation before its cost is compared to \(C\).

\subsection{Optimized cost coefficients}
The common limiting cost is \(F_0(Z)=Z+2Z/(Z-1)\), minimized at
\(T\), with \(F_0''(T)=r\). The first-order functions for the
diagonal and competing costs, respectively, are
\[
 f_{1d}(Z)=\frac{Z\{2(1+\beta)+r-m_0(Z-1)\}}{(Z-1)^2},
 \qquad f_{11}(Z)=-\frac{(1+\beta)Z}{(Z-1)^2}.
\]
For a first-order function \(f_1\), the stationary drift is
\(-f_1'(T)/r\). At \(\beta=\beta_*\) the drifts are
\((13+10r)/12\) and \(-(8+5r)/12\). Joint analyticity of the
scalar formulas gives a uniform derivative expansion on a fixed
interval about \(T\). The first-order functions are independent of
\(a,b\), their square-root increments first contribute at order
\(h^{5/2}\), and \(\beta-\beta_*=O(h)\). Thus
\(\partial_ZF=F_0'+h f_1'(\,\cdot\,;\beta_*)+O(h^2)\) on each
branch, and the derivative at the drift radius is \(O(h^2)\).
The uniform positive lower bound on curvature places the true
stationary radius within \(O(h^2)\) of it. Taylor's theorem at that
stationary radius, with bounded upper curvature, gives a cost
error of \(O(h^4)\). The optimized
second-order coefficient equals the coefficient at \(Z=T\)
minus \(f_1'(T)^2/(2r)\).

Here are the algebraic expansions used in the calculation. Put
\(x=1+\beta\) and write \(A=1+A_1h+A_2h^2+O(h^3)\),
\(D=1+D_1h+D_2h^2+O(h^3)\),
\(m=m_0+m_1h+O(h^2)\). From the defining matrix,
\begin{align*}
 A_1&=-x, & A_2&=\beta(G+\beta),\\
 D_1&=-x-r, &
 D_2&=G+a+\beta(GT+G+T+\beta+1/s_0),\\
 m_1&=-a-b/s_0^2+\beta(-GT+\tau/s_0^2).
\end{align*}
In the diagonal star fraction, write the denominator as
\(Z-1+H_1'h+H_2'h^2+O(h^3)\), where
\(H_i'=A_iQ+D_iS\). The numerator of \(n_up(Q,S)\) is
\(Z+N_1'h+N_2'h^2+O(h^3)\), where
\[
 \begin{aligned}
 N_1'&=S(A_1-m_0)+QD_1,\\
 N_2'&=S(A_2-m_1-m_0A_1)+QD_2+QS\,r(m_0-r).
 \end{aligned}
\]
Thus its second coefficient is
\[
 \frac{N_2'}{Z-1}
 -\frac{N_1'H_1'+ZH_2'}{(Z-1)^2}
 +\frac{Z(H_1')^2}{(Z-1)^3}.
\]
Add the interchanged expression and use \((Q,S)=(1,T-1)\)
or \((T/2,T/2)\) at \(Z=T\). For the competing branch let
\(X=U/A,\ X'=J+DU/A\), so its centered cost at \(Z\) is
\[
 Z+2+\frac{2(1-(X-X')^2Z^2/4)}{(X+X')Z/2-1}.
\]
The expansions are
\[
 X=1+\beta h-T\beta h^2+O(h^3),\quad
 X'=1+h+\{G+\beta(GT+1+1/s_0)\}h^2+O(h^3).
\]
Together with the drift corrections these formulas give the
following table. In it the common constant is \(C_*\) and the
common coefficient of \(h\) is \(-5/6-2r/3\).
\[
\begin{array}{c|c|c}
 \text{cost}&[h^2]&[h^{5/2}]\\ \hline
 V_d&11/3+749r/288-2B\lambda&3+7r/4\\
 W_d&47/12+749r/288-2B\lambda&3+7r/4\\
 C&-25/6-145r/48+B\lambda&0
\end{array}
\]
The table applies along \eqref{eq:tiepath}. At other limiting
values of \(a,b\), the two diagonal second-order coefficients
shift by the same amount. The terms proportional to \(\lambda\)
come from replacing \(\beta_*\)
by \(\beta_*-\lambda h\) in \(f_1(T)\). The \(\sqrt h\) slack
adds \(h^{5/2}\) to \(D\) and \(-(1+1/s_0^2)h^{5/2}\) to \(mh\).
Consequently the common diagonal coefficient at that order is
\[
 \frac{T(2+1/s_0^2)}{r}-\frac{T^2}{r^2}=3+\frac{7r}{4}.
\]
In the competing cost \(X,X'\) have second-order coefficients
independent of \(a,b\), so there is no such term.

\subsection{Choosing the minimizing orientation}
The switch values below refer to \eqref{eq:tiepath}.
Set \(J_5=3+7r/4\). The differences \(C-V_d,C-W_d\) equal
\(3B(\lambda-\lambda_i)h^2-J_5h^{5/2}+O(h^3)\), respectively,
where
\[
 \lambda_V=\frac{982+637r}{432},\qquad
 \lambda_W=\frac{910+709r}{432},\qquad
 \lambda_W-\lambda_V=\frac{1}{12B}.
\]
For fixed \(\lambda<\lambda_V\) both minima are competing and the
gap is zero. For \(\lambda_V<\lambda<\lambda_W\) the unrestricted
minimum is diagonal and the centered one is competing. The
leading gap there is \(3B(\lambda-\lambda_V)h^2\).
For \(\lambda>\lambda_W\) both are diagonal. At a fixed threshold
the competing cost wins the corresponding tie because of
\(-J_5h^{5/2}\). In particular the fixed value \(\lambda_W\)
gives \(h^2/4-J_5h^{5/2}+O(h^3)\) for the gap.

For moving \(\lambda\) use the finite switch curves. The optimized
branches on this path are analytic in \(\sqrt h,\lambda\) by the
stationary equations with positive curvature. After division by
\(h^2\), each difference has limiting \(\lambda\)-derivative
\(3B>0\) at its root. Thus the corresponding finite root has
\[
 \lambda_i(h)=\lambda_i+
       \left(\frac13+\frac{5r}{6}\right)\sqrt h+O(h),
 \qquad i\in\{V,W\}.
\]
No comparison based solely on the fixed-\(\lambda\) limiting sign
is needed to control the gap across these curves.

\section{The uniform cubic bound and attainment}\label{sec:upper}
The comparison of the two surviving orientations is exact by
Lemma~\ref{lem:centering} and localization:
\begin{equation}\label{eq:gapmin}
 W-V=\min(W_d,C)-\min(V_d,C)
     =\min\{W_d-V_d,\max(0,C-V_d)\}.
\end{equation}
The last equality follows by considering \(C\) below \(V_d\),
between \(V_d,W_d\), or above \(W_d\). This is the mechanism
that controls moving approaches to either switch.

For arbitrary bounded \(a,b\) put \(d_a=a_\beta-a\),
\(d_b=b_\beta-b\), and \(q_*=\max\{0,d_a/T^2,Td_b\}\).
At the relaxed endpoint minimum \(Z_e\), the shifted cap
and gauge thresholds from \cite[\S5]{cs} give
\[
 Z_e-C_h-1=h\,d_a/T^2+O(h^2),\qquad
 Q_g(Z_e)-1=h\,T d_b+O(h^2).
\]
In the second formula one uses \(\partial_QD_g\to1/r\)
and the first-order gauge residual at \(Q=1\). Taking the
maximum in \eqref{eq:diagonalclip} gives
\(Q^\sharp(Z_e)=1+hq_*+O(h^2)\) uniformly, including when
two constraints tie. The product increases from \(Z_e-1\) by
\(\tau q_*h+O(h^2)\). The derivative of \(F_h\) in \(QS\)
is \(T^2h^2+O(h^3)\) there by \cite[\S5]{cs}, so the endpoint
penalty is \(Tq_*h^3+O(h^4)\).

For clarity, write \(f(Z)=F_h(1,Z-1)\) and
\(J_0(Z)=F_h(Q^\sharp(Z),S^\sharp(Z))-f(Z)\).
The implicit gauge root has uniformly bounded derivative because
\(\partial_QD_g\) stays positive. The cap and the maximum preserve
uniform Lipschitz bounds, and the product derivative and its
first derivatives are \(O(h^2)\) on the fixed \(Z\)-interval.
Thus \(J_0\) is \(O(h^2)\)-Lipschitz there. If \(Z_V\) minimizes
\(f+J_0\), strong convexity of \(f\) with \(f''\ge\kappa>0\)
gives
\[
 \frac{\kappa}{2}|Z_V-Z_e|^2
  \le J_0(Z_e)-J_0(Z_V)\le C_1h^2|Z_V-Z_e|.
\]
It follows that the radius change is \(O(h^2)\) and the cost
error from evaluating at \(Z_e\) is \(O(h^4)\). This argument
applies even at simultaneous cap and gauge switches.

The relaxed diagonal gap from the scalar calculation of
\cite[\S2.2 and \S5]{cs} has cubic coefficient
\((18+11r)/16-(s_0a+Gb)/8+(6r+3)\beta/8\).
The rational functions for the cap, gauge root equation and two
relaxed costs extend analytically across \(h=0\). On the fixed
interval of Lemma~\ref{lem:uniformdiagonal}, the denominators
are bounded away from zero, the gauge-root derivative in \(Q\)
is bounded below, and the limiting scalar curvature is positive.
The implicit function theorem and compactness therefore give
common neighborhoods for the root and each stationary radius.
Their Taylor remainders in \(h\) are bounded uniformly by
the corresponding derivatives on a smaller compact neighborhood.
This applies to the expansions of \cite[\S5]{cs} also when
\(\beta\) moves across \(\beta_*\). The maximum in
\eqref{eq:diagonalclip} uses the Lipschitz estimate above.
Subtract the endpoint penalty
and write the coefficient in shifted parameters to obtain
\[
 W_d-V_d=\frac{h^2}{4}
 +\left[c_0+\frac{6r+1}{8}\beta+
             \frac{s_0d_a+Gd_b}{8}-Tq_*\right]h^3+O(h^4).
\]
The threshold gain \((s_0d_a+Gd_b)/8\) and the penalty
\(-Tq_*\) together contribute at most
\(-3Tq_*/4\). Indeed \(d_a\le T^2q_*\), \(d_b\le q_*/T\),
and \(s_0T^2+G/T=2T\). If the actual gap is positive,
\eqref{eq:gapmin} implies \(V_d<C\). The uniformly valid
first-order comparison
\[
 C-V_d=-3B(\beta-\beta_*)h+O(h^2)
\]
then forces \(\beta\le\beta_*+O(h)\). Substituting into the
diagonal gap gives the uniform upper coefficient
\(c_0+(6r+1)\beta_*/8=(36+35r)/48\), with an \(O(h^4)\)
remainder. A zero gap satisfies the same upper bound
for sufficiently small \(h\).

On the square-root-slack path, a fixed \(\lambda>\lambda_W\)
places both minima in the diagonal orientation, so the normalized
cubic excess tends to \((36+35r)/48\). To attain the same
coefficient in a box containing the limiting thresholds
\((a_{\beta_*},b_{\beta_*})\) even at its boundary, take
\[
 a=a_{\beta_*},\qquad b=b_{\beta_*},\qquad
 \beta=\beta_*-\lambda h,\quad \lambda>\lambda_W .
\]
Here \(d_a,d_b\) are negative of order \(h\), so \(q_*=0\).
A finite residual can still make the correction in
\eqref{eq:diagonalclip} of order \(h^2\), costing \(O(h^4)\).
The second-order coefficients determining the orientation
choices are the same as on the slack path. Both minima are
therefore diagonal, and \(\delta(K)=h\) converts their cubic
expansion to the intrinsic excess. This path also fits a box
that is degenerate in \(a\) or \(b\) at the threshold.

\Needspace{8\baselineskip}
\section{Scope, further extensions, and assurance}
\paragraph{Scope and further directions.}
The uniform result concerns the displayed family with bounded \(a,b\)
and compact interior \(\beta\)-intervals. Other decagon profiles and
the sharp cubic coefficient over all symmetric decagons remain open.
The proof gives no effective common cutoff.

\paragraph{Research standard, status and verification.}
The author uses his own published \emph{AI Assisted Mathematical
Research Public Release Standard}, version 2.6, editorial edition 2,
and its organization and readability companion \cite{aimr,guide}.
The claims are provisional analytic candidates. The metric conclusion
uses exact contacts and the index results use the stated predecessor
premises. Exact replays test coefficient identities and selected
containment and gauge incidences. They do not certify lower bounds or
optimality. The continuous argument supplies the
uniform lower comparisons and attainment.

\paragraph{AI assistance and actual human assessment.}
Robert Barritz directed the investigation and retains responsibility for
the work. Codex and participating AI subtasks developed the argument,
ran exact checks and prepared the manuscript and support. ChatGPT
provided a separate adversarial review of the proof note. It supported
the metric and local centering arguments and assessed the global index
conclusions under the stated premises. Claude (Anthropic) provided
final-cycle adversarial review of the Revision~1 manuscript and
identified exposition and support clarifications. A separate Claude
instance reviewed the 12 November Version~1 and identified where the
uniformity argument and source references needed more detail. The
companion report distinguishes the reviewed editions from this
successor and records the scope of each review. The extent of the author's
own technical examination is undocumented. Qualified human mathematical
examination and formal proof verification are undocumented.

\paragraph{Tools and supporting material.}
The support ZIP contains the Verification and Reproducibility Report,
the finite checkers and the offline replay instructions. Its README
identifies the report and the cited source editions. The report is at
\path{report/PLANAR_DECAGON_ORIENTATION_TIE_VERIFICATION_REPORT_V1_20261113.pdf}.

\paragraph{Reuse and corrections.}
The intended license for original release material is CC0 1.0.
Third-party material retains its own terms. Report corrections with
the edition and affected statement at
\url{https://tally.so/r/XxVr7O}.

\Needspace{9\baselineskip}


\begin{thebibliography}{99}
\bibitem{bl}
K. Bezdek and A. E. Litvak, \emph{On the vertex index of convex bodies},
Adv. Math. \textbf{215} (2007), 626--641.
\href{https://doi.org/10.1016/j.aim.2007.04.016}{doi:10.1016/j.aim.2007.04.016}.
\bibitem{cs}
R. Barritz, \emph{An improved cubic centering-gap bound for symmetric
decagons}, Version 1, 12 November 2026.
\href{https://doi.org/10.5281/zenodo.24172914}{doi:10.5281/zenodo.24172914}.
\bibitem{split}
R. Barritz, \emph{A cubic centering-gap coefficient above one for symmetric
decagons}, Version 1, 11 November 2026.
\href{https://doi.org/10.5281/zenodo.24146305}{doi:10.5281/zenodo.24146305}.
\bibitem{hex}
R. Barritz, \emph{The vertex index of the affine-regular hexagon},
Version 1 (2026).
\href{https://doi.org/10.5281/zenodo.23733326}{doi:10.5281/zenodo.23733326}.
\bibitem{oct}
R. Barritz, \emph{Symmetric octagons with vertex index above the hexagonal
value}, Version 1 (2026).
\href{https://doi.org/10.5281/zenodo.23847073}{doi:10.5281/zenodo.23847073}.
\bibitem{nl}
R. Barritz, \emph{No linear centering gap for octagons near an affine-regular
hexagon}, Version 1 (2026).
\href{https://doi.org/10.5281/zenodo.23924824}{doi:10.5281/zenodo.23924824}.
\bibitem{aimr}
R. Barritz, \emph{AI Assisted Mathematical Research Public Release Standard
(AIM-R)}, version 2.6, editorial edition 2 (2026).
\href{https://doi.org/10.5281/zenodo.23844700}{doi:10.5281/zenodo.23844700}.
\bibitem{guide}
R. Barritz, \emph{Organization and readability of mathematical papers prepared
with AI}, Version 1 (2026).
\href{https://doi.org/10.5281/zenodo.23844043}{doi:10.5281/zenodo.23844043}.
\end{thebibliography}
\end{document}